\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\title{The minimal recurrence order of odd distance-power determinants}
\author{Daniel Cahill\\\small Independent researcher, Ireland}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $x$ be an indeterminate and let $D_n$ be the determinant of the $n\times n$ matrix with diagonal $x$ and off-diagonal entries $|i-j|^{2m-1}$. Alekseyev and Khomovsky proved that its eventual homogeneous constant-coefficient recurrence over $\Q(x)$ has order at most $((2m^2+1)3^m+1)/2$, with equality known for $m=1,2,3$. We prove equality for every $m\ge1$. The argument separates the reciprocal roots of a one-parameter Eulerian polynomial by Galois conjugacy and a Laurent valuation. Full and near-full Hankel identities force nonzero scalar amplitudes with strictly negative reciprocal-pair products. The resulting sign rule excludes cancellation between all maximal-degree contributions in the middle Hankel expansion. A companion Lean 4 proof verifies the unrestricted minimal eventual recurrence order over the rational function field, including the underlying determinant recurrences and the noncancellation argument.
\end{abstract}
\noindent\textbf{Keywords.} Toeplitz determinants; Dodgson condensation; Eulerian polynomials; Hankel determinants; recurrence order.\\
\textbf{MSC 2020.} 15A15, 15B05, 39A06, 05A05, 03B35.

\section{The original recurrence question}
Fix an integer $m\ge1$ and put $p=2m-1$, $r=p+1=2m$, and $d=2r$. Work over $K_0=\Q(x)$ and define
\[
 b_i=\begin{cases}x&i=0,\\ |i|^p&i\ne0,\end{cases}
 \qquad C_t(s)=\det(b_{s+j-i})_{0\le i,j<t},\qquad D_t=C_t(0).
\]
The empty determinant is $1$. Write $E$ for the forward shift. An annihilator means a nonzero polynomial $g(E)$ whose application to the sequence vanishes for all sufficiently large indices. Its degree is the recurrence order; over a field it can be made monic.

Alekseyev and Khomovsky established the upper bound in \cite[Theorem 4.17, equation (53)]{AK26b}, and in \cite[Theorem 5.15]{AK26a} established the least orders $5,41,257$ for $p=1,3,5$. The higher positive odd powers were left open.

\begin{theorem}\label{thm:main}
For every integer $m\ge1$, the least degree of an eventual annihilator of $(D_n)_{n\ge0}$ over $\Q(x)$ is
\[
 \boxed{\displaystyle d_m=\frac{(2m^2+1)3^m+1}{2}}.
\]
\end{theorem}
The theorem concerns the generic indeterminate diagonal, not equality after any given numerical specialization of $x$. Its new range includes every odd $p\ge7$. We give the determinant reduction explicitly to keep the minimality argument independent of a transfer-state dimension bound.

\section{The fundamental scalar and its Hankel identities}
Set $\kappa=C_r(r)$. We first give a nonvanishing argument for the interior minors. A matrix with entries $(u_i+v_j)^p$, for distinct positive $u_i$ and distinct nonnegative $v_j$, is nonsingular whenever its size $s\le p+1$. Indeed, if a linear combination of the $s$ shifted powers vanishes at $s$ distinct nonnegative points, divide by the first shifted power and differentiate. For $s>1$, Rolle's theorem gives $s-1$ distinct zeros of the derivative. Multiplying by the common nonzero denominator produces a linear combination of the other $s-1$ shifted powers with exponent $p-1$, their coefficients multiplied by nonzero numbers $p(u_1-u_i)$. Induction forces those coefficients to vanish; the first coefficient then vanishes too. The one-term case is immediate.

For $0\le s\le r$ and $t=s+k$, $k\ge0$, the coefficient of $x^k$ in $C_t(s)$ is, up to a row permutation sign, the determinant of
\[
 ((s+k+j-i)^p)_{0\le i,j<s}.
\]
This follows by selecting all $k$ entries containing $x$ in the determinant. Their complementary minor is precisely the displayed matrix; no term of higher degree is possible. Its shifted arguments are positive, so the preceding argument proves $C_t(s)\ne0$. Reflection $C_t(s)=C_t(-s)$ follows by transposition. In particular $\kappa\ne0$. The explicit value $\kappa=(p!)^r$ is also obtained by binomial expansion and ordinary Vandermonde determinants, but is unnecessary here.

For $s\ge r+1$ and $t\ge r+1$, the first $r+1$ rows involve only positive polynomial arguments and are linearly dependent, so $C_t(s)=0$. In the size-$r+1$ matrix at shift $r$, the polynomial matrix has rank at most $r$; only its bottom-left zero is replaced by $x$. The associated cofactor is $C_r(r+1)=C_r(r)$, since the determinant of the $r$-by-$r$ pure polynomial kernel does not change under simultaneous translation of the shifts. For example, expanding $(s+j-i)^p$ in powers of $j$, the coefficient evaluation matrix has degrees $p,p-1,\ldots,0$ in $s-i$ with fixed leading coefficients; its determinant is translation independent. Thus $C_{r+1}(r)=\kappa x$. Desnanot--Jacobi with the vanishing exterior minor, and induction, now give
\begin{equation}\label{eq:boundary}
 C_{r+n}(r)=C_{r+n}(-r)=\kappa x^n\qquad(n\ge0).
\end{equation}
These boundary and nonzero-bulk properties are consistent with \cite[Theorem 5.12 and equation (112)]{AK26a}.

Put
\[
 X_j(n)=C_{r+n}(j-r),\quad
 R_j(n)=(-1)^{\binom j2}\frac{X_j(n)}{\kappa x^n},
 \quad s_n=(-1)^n R_1(n).
\]
Then $R_0(n)=1$, and the adjacent-minor Desnanot--Jacobi identity gives
\[
 R_j(n-1)R_j(n+1)=R_j(n)^2+R_{j-1}(n)R_{j+1}(n)
 \qquad(1\le j<d,\ n\ge1).
\]
Here the plus sign comes from the adjacent gauges $(-1)^{\binom j2}$. The determinant of the $j$-by-$j$ uncentered Hankel matrix will be denoted $H_j(u;t)=\det(u_{t+i+l})_{0\le i,l<j}$. Its centered form satisfies the same plus-sign identity. Induction in $j$, starting from $H_0=1$, $H_1(R_1;t)=R_1(t)$ and dividing by the nonzero preceding minor, gives
\[
 H_j(s;t)=(-1)^{jt}R_j(t+j-1),\qquad 0\le j\le d.
\]
The size-zero determinant is interpreted separately. The factor $(-1)^{jt}$ comes from extracting signs from rows and columns. Since $d=4m$ and $r=2m$, reflection and \eqref{eq:boundary} yield the three key identities
\begin{align}
 H_d(s;t)&=1,\label{eq:full}\\
 H_{d-1}(s;t)&=-s_{t+d-2},\label{eq:near}\\
 H_r(s;t)&=(-1)^{\binom r2}\frac{D_{r+t+r-1}}{\kappa x^{t+r-1}}.\label{eq:middle}
\end{align}
The underlying Hankel normalization is also related to \cite[equation (22)]{AK26b}.

\section{The exact scalar annihilator}
Write $h=r-1$ and $F_t=C_t(h)$. Set $\alpha_a=(-1)^a\binom ra$ for $0\le a\le r$ and
\[
 q_j=\sum_{a=0}^r\alpha_a b_{h+j-a}.
\]
For $j<1-r$ or $j>1$ all arguments have the same strict sign, so an $r$th difference of a polynomial of degree $r-1$ vanishes. At $j=1$ the only exceptional value is the replacement of the polynomial value zero by $x$, yielding $q_1=x$. 

Right multiply $(b_{h+j-i})_{0\le i,j<t}$ by $(I-U_t)^r$, where $U_t$ is the upper unit shift. This has determinant one. Columns after the first $r$ columns have entries $q_{j-i}$, and their first $r-1$ rows vanish. For $t\ge2r$, expand along the last row. In the first $r$ columns the entries are polynomials in $t$ of degree at most $r-1$; their unsigned cofactors are $\beta_j x^{t-r}$, where $\beta_j$ is the fixed determinant on the first $r-1$ rows and first $r$ columns with column $j$ removed. This follows by the block triangular decomposition, with $q_1=x$ on the right-block diagonal. In late column $j=t-k$ ($1\le k\le r$) the entry is $q_{1-k}$; its unsigned cofactor is $F_{t-k}x^{k-1}$. Indeed the first $t-k$ rows and columns retain the determinant-one truncated stencil, the upper-right block is zero, and the remaining triangular block has diagonal $x$. All other last-row entries vanish. Keeping the last-row cofactor signs gives, for some polynomial $\Pi$ of degree at most $r-1$,
\begin{equation}\label{eq:fund}
 F_t-\sum_{k=1}^r(-1)^{k-1}q_{1-k}x^{k-1}F_{t-k}
 =(-1)^t x^{t-r}\Pi(t).
\end{equation}
This is the fundamental recurrence of \cite[Lemma 4.16, equations (46)--(52)]{AK26b}; the direct stencil argument avoids assuming any unproved earlier bound.

Define the Eulerian polynomials $A_p(z)$ by the formal power series
\[
 \sum_{k\ge1} k^p z^k=\frac{zA_p(z)}{(1-z)^{p+1}}.
\]
Their recurrence is $A_1=1$ and
\[
 A_{p+1}=(1+pz)A_p+z(1-z)A_p'.
\]
Induction gives degree $p-1$, leading and constant coefficients one, reciprocity, and $A_p(1)=p!$. In particular multiplication of the positive tail by $(1-z)^r$ gives $zA_p(z)$. Multiplication of the negative tail, expanded separately in $z^{-1}$, gives $z^{r-1}A_p(1/z)=zA_p(z)$, since $r$ is even. These are formal one-sided calculations, not a bilateral convergence assumption. The isolated $b_0=x$ contributes $x(1-z)^r$. It follows that
\[
 z^{r-1}\sum_{j=1-r}^1q_j z^j=Q_x(z),
 \qquad Q_x(z)=x(1-z)^r+2zA_p(z).
\]
The characteristic polynomial of the homogeneous part of \eqref{eq:fund} is $x^{r-1}Q_x(-z/x)$. The right side is killed by $(E+x)^r$. Substitute $F_{r+n}=\kappa(-x)^n s_n$ in the resulting recurrence, using reflection to identify the fundamental shifted minor. This gives
\begin{equation}\label{eq:ann}
 (E-1)^r Q_x(E)s=0.
\end{equation}
The index $t\ge2r$ in \eqref{eq:fund} gives the normalized forward recurrence from index $n=0$, so no pre-tail values are needed.

\section{The actual reciprocal roots are multiplicatively independent}
The Eulerian recurrence also proves that $A_p$ has $p-1$ distinct negative real roots. The assertion holds for $A_1=1$. At each simple root $a$ of $A_p$, the successor has value $a(1-a)A_p'(a)$. These signs alternate, and the endpoint signs at negative infinity and at zero give one root in each intervening interval. The degree increases by one, so all these roots are simple. This gives the induction, including $A_2=1+z$.

At $x=0$, $Q_0(z)=2zA_p(z)$ has $r-1$ simple roots, including zero and $r-2$ negative nonzero real roots. Each lifts uniquely to a formal power series in $\R[[x]]$: after choosing coefficients of orders below $j$, the coefficient of $x^j$ in the polynomial evaluated at the provisional root is affine in the next coefficient, with nonzero linear factor $Q_0'(a)$. The zero-root lift starts $-x/2$. Reciprocity of $Q_x$ yields its reciprocal as the remaining root, with a pole. In the naturally ordered Laurent series field $K=\R((x))$, all $r$ roots are distinct and negative. Exactly one has valuation $1$, exactly one valuation $-1$, and the others have valuation zero. Neither $1$ nor $-1$ is a root, since $Q_x(1)=2p!$ and $Q_x(-1)$ has nonzero $x$ coefficient. Partition them into reciprocal pairs
\[
 \Omega=\{\rho_i,\rho_i^{-1}:1\le i\le m\},
\]
choosing the representatives $\rho_i<-1$.

The primitive linear pencil $Q_x$ is irreducible over $\Q(x)$. In $\Q[z][x]$ its two coefficients are relatively prime, since $A_p(1)\ne0$. It is linear in $x$ over $\Q(z)$, so Gauss's lemma implies irreducibility in $\Q[x,z]$ and then in $\Q(x)[z]$. The splitting field is a finite separable extension of $K_0$, embedded in $K$ by the actual Laurent roots. Its Galois group acts transitively on the roots.

\begin{lemma}\label{lem:independent}
If $e_i\in\Z$ and $\prod_i\rho_i^{e_i}=1$, then every $e_i=0$.
\end{lemma}
\begin{proof}
For each $j$ apply a Galois automorphism sending $\rho_j$ to the unique root of valuation $1$. Its reciprocal maps to the unique root of valuation $-1$. None of the other representatives maps to either of those two roots, since they are distinct and contain no reciprocal pair. Applying the Laurent valuation to the transported relation gives $e_j=0$. Repeat for all $j$.
\end{proof}
In particular the $3^m$ geometric modes indexed by $e\in\{-1,0,1\}^m$ are distinct. This is independence for the actual one-parameter pencil, not an independence assumption about formal root symbols.

\section{Confluent scalar modes and the reciprocal sign}
For distinct nonzero bases $\alpha$, the exponential-polynomial sequences $\alpha^n P_\alpha(n)$ are independent. Indeed $(E-\alpha)$ reduces the polynomial degree in the $\alpha$-mode by exactly one until it kills the mode; $(E-\beta)$ for $\beta\ne\alpha$ preserves the degree and multiplies the leading coefficient by $\alpha-\beta$. Applying powers that kill every other mode isolates any given nonzero polynomial mode, which cannot vanish eventually in characteristic zero. It follows also that the least eventual annihilator is the product of $(E-\alpha)^{1+\deg P_\alpha}$ over its nonzero modes.

By \eqref{eq:ann}, the fundamental scalar has the expansion
\begin{equation}\label{eq:scalar}
 s_n=P(n)+\sum_{\alpha\in\Omega}c_\alpha\alpha^n,
 \qquad\deg P\le r-1.
\end{equation}
Indeed, the $d$ independent candidate sequences (polynomial degrees $0,\ldots,r-1$ at $1$ and one at each simple root) satisfy the order-$d$ monic recurrence and provide a basis of its initial-value space.

Let $V_l$ have rows $i=0,\ldots,l-1$, columns $i^q$ for $0\le q<r$, and columns $\alpha^i$ for $\alpha\in\Omega$. Taylor expansion gives the exact factorization
\begin{equation}\label{eq:fac}
 (s_{t+i+j})_{0\le i,j<l}=V_l B(t)V_l^{\mathsf T},
 \quad
 B(t)=B_P(t)\oplus\operatorname{diag}(c_\alpha\alpha^t),
 \quad
 (B_P(t))_{q,u}=\frac{P^{(q+u)}(t)}{q!u!}.
\end{equation}
Every square evaluation matrix consisting of the first $k$ polynomial columns and any distinct simple roots is nonsingular: its column dependence would give a sequence annihilated by the monic product of the associated factors and vanishing for the full initial window, hence identically zero by recurrence uniqueness and then by independence. This includes $V_d$.

By \eqref{eq:full}, $B(t)$ is nonsingular. Thus $\deg P=r-1$ (otherwise its last row is zero), and all $c_\alpha\ne0$. Writing $A$ for the leading coefficient of $P$, the antidiagonal of $B_P(t)$ consists of the constants $A\binom{r-1}{q}$; entries beyond it vanish. Hence its determinant is a nonzero constant and its inverse has polynomial entries in $t$.

We derive the sign identity using the near determinant. Since the full Hankel determinant is $1$, the last diagonal entry of its inverse is the determinant of its leading principal $(d-1)$-by-$(d-1)$ minor, $H_{d-1}(s;t)$. Let $v=V_d^{-1}e_{d-1}$, with $e_{d-1}$ the last unit column. For every $\alpha$, $v_\alpha\ne0$: if this coefficient vanished, the associated exponential-polynomial combination would satisfy the monic recurrence of order $d-1$ obtained by omitting the root $\alpha$. Its first $d-1$ values are zero, so its last value would also be zero, contradicting the chosen unit column. From \eqref{eq:fac} we therefore obtain
\[
 H_{d-1}(s;t)=v^{\mathsf T}B(t)^{-1}v
 =R(t)+\sum_{\alpha\in\Omega}\frac{v_\alpha^2}{c_\alpha}\alpha^{-t},
\]
where $R(t)$ is a polynomial. Comparing the coefficient of $\alpha^{-t}$ with \eqref{eq:near} by independence proves
\begin{equation}\label{eq:sign}
 c_\alpha c_{\alpha^{-1}}=-v_\alpha^2\alpha^{d-2}<0.
\end{equation}
This is a strict sign in the actual ordered field $K$, since $v_\alpha\ne0$ and $d-2$ is even.

\section{No cancellation in the middle determinant}
Apply Cauchy--Binet twice to \eqref{eq:fac} with $l=r$. For a chosen subset $S\subseteq\Omega$, both selections must include exactly the same simple-root subset: a mismatched simple row or column of the block minor is zero. Let $k=r-|S|$ and let $I,J$ be the selected polynomial indices, each of size $k$. With a common order of columns, the corresponding term is
\begin{equation}\label{eq:terms}
 \det V_r[:,I\cup S]\,\det V_r[:,J\cup S]\,
 \det B_P(t)[I,J]\left(\prod_{\alpha\in S}c_\alpha\right)
 \left(\prod_{\alpha\in S}\alpha\right)^t .
\end{equation}
The polynomial degree of the middle minor is at most
$k(r-1)-\sum I-\sum J$. Consequently its maximal possible degree is $k(r-k)$, reached only by $I=J=\{0,\ldots,k-1\}$. This includes the empty minor. At these first $k$ indices, the coefficient of that degree is
\[
 A^k\det\left(\frac{(r-1)!}{q!u!(r-1-q-u)!}\right)_{0\le q,u<k}.
\]
An entry with $r-1-q-u<0$ is zero. Factor positive quantities $(r-1)!/q!$ from rows and $1/(u!(r-1-u)!)$ from columns. The remaining matrix is the falling-factorial evaluation matrix on the decreasing arguments $r-1-u$. Its determinant is a Vandermonde with sign $(-1)^{k(k-1)/2}$ and is nonzero. The two outer evaluation determinants in \eqref{eq:terms} are then equal and nonzero by the confluent independence argument. Thus for each fixed $S$ the unique top polynomial term has degree $k(r-k)$, with sign
\begin{equation}\label{eq:top}
 \operatorname{sgn}(A)^k(-1)^{k(k-1)/2}
 \operatorname{sgn}\left(\prod_{\alpha\in S}c_\alpha\right).
\end{equation}

Label a root subset $S$ by $e\in\{-1,0,1\}^m$, with $e_i=1$ or $-1$ selecting only the corresponding representative or reciprocal, and $e_i=0$ selecting both or neither. Let $z$ count the zero entries and $b$ count complete pairs selected. Then
\[
 |S|=m-z+2b,\qquad k=m+z-2b,\qquad 0\le b\le z.
\]
The geometric base in \eqref{eq:terms} is $a_e=\prod_i\rho_i^{e_i}$. Its maximum possible polynomial degree is $m^2$ if $z$ is even, or $m^2-1$ if $z$ is odd. This follows from
$k(2m-k)=m^2-(k-m)^2$ and $k\equiv m+z\pmod2$. The maximizing $k$ is $m$ in the even case and $m-1$ or $m+1$ in the odd case; the corresponding choices of $b$ are feasible, by choosing complete pairs from the $z$ zero entries.

For a fixed label and maximizing $k$, the singleton amplitudes are common. Equation \eqref{eq:sign} says that every selected complete pair contributes a negative product. All maximal terms for this $k$ therefore have the same nonzero sign. When there are two maximizing values of $k$, increasing $k$ by $2$ reduces $b$ by $1$, flipping the complete-pair sign; the exponent $k(k-1)/2$ simultaneously increases by $2k+1$, also flipping its sign. The sign of $A^k$ is unchanged. The two flips cancel.

Hence every term of highest degree in a fixed mode has the same sign, smaller-degree terms cannot affect its coefficient, and at least one highest-degree term exists. We have proved
\begin{equation}\label{eq:middlemodes}
 H_r(s;t)=\sum_{e\in\{-1,0,1\}^m} a_e^t P_e(t),
 \qquad \deg P_e=m^2-(z(e)\bmod 2).
\end{equation}
Every coefficient polynomial is nonzero and every $a_e$ is distinct by Lemma~\ref{lem:independent}. This is the essential scalar noncancellation, not merely an upper bound on the number of transition states.

\section{Exact order and field descent}
Multiplying by the nonzero constant and $x^t$ in \eqref{eq:middle} changes every base $a_e$ to $xa_e$, leaving all degrees and distinctness intact. An index shift also preserves the eventual annihilator ideal. The exact degree over $K$ is therefore, by the independence and lowering argument,
\[
 \begin{aligned}
 \sum_{e\in\{-1,0,1\}^m}(1+\deg P_e)
 &=m^2 3^m+\#\{e:z(e)\text{ is even}\}\\
 &=m^2 3^m+\frac{3^m+1}{2}
 =\frac{(2m^2+1)3^m+1}{2}.
 \end{aligned}
\]
The parity count follows from the sum of all weights $(-1)^{z(e)}=(2-1)^m=1$ and the total $3^m$.

Finally the least eventual order is unchanged upon extending the coefficient field. Indeed, any annihilator over $K_0$ is also an annihilator over $K$. Conversely if a monic polynomial over $K$ annihilates a sequence in $K_0$ on a tail, apply a $K_0$-linear retraction $K\to K_0$ (identity on $K_0$) to its coefficients and each eventual recurrence equation. The resulting polynomial is monic of the same degree over $K_0$ and annihilates the original sequence. Such a retraction exists by extending $1$ to a vector-space basis. Thus the exact order computed over $K$ is the exact order over $\Q(x)$, proving Theorem~\ref{thm:main}.

\section{Formal verification and reproduction}
The accompanying Lean 4 project uses \texttt{RatFunc \ensuremath{\mathbb Q}} for the rational function field and the actual Laurent series field over the reals for the auxiliary ordered extension. The statement \texttt{OddDistance.original} proves \texttt{OddDistance.Original}: for all natural $m\ge1$ the determinant sequence has a monic eventual annihilator of the displayed degree, and every nonzero eventual annihilator has at least that degree. The diagonal is literally \texttt{RatFunc.X}; off-diagonal entries are the natural absolute distance to the power $2m-1$. In particular the assertion is neither a numerical specialization nor a finite certificate.

The formal route proves the boundary and stencil identities directly; it does not treat the cited papers' results as axioms. The pure-power minor proof uses the Rolle argument above, and normalization uses the nonzero boundary minor rather than a formula for its value. The scalar independence proof uses the binomial polynomial basis. The middle determinant proof uses double Cauchy--Binet with all selection maps: repeated and incompatible selections vanish, and a common positive squared permutation factor accounts for the multiplicity of the enumerations. It proves exact degree bounds and a positive common-sign sum for every ternary mode. The final field descent uses the linear retraction argument.

The reproduction archive contains the complete Lean source, pinned Lean 4.19.0 and Mathlib revision, manuscript source, build instructions and kernel/axiom audit logs. The original theorem is checked with trust level zero using only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. No finite numerical computation is used to establish the theorem. The known upper bound and equality for the first three odd powers are properly attributed to Alekseyev and Khomovsky.

\paragraph{Disclosure.}
Daniel Cahill directed the research. The proof, formalization and manuscript were primarily developed with AI assistance; the accompanying formal proof is provided for independent checking. The mathematical statements and formal proof are supplied for independent verification. No external research funding or competing interests are claimed.

\end{document}